\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.85in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A finite equivalence test for signed forbidden patterns},pdfauthor={Sarvesh Kapre}}
\begin{document}
\begin{center}
{\Large\bfseries A finite equivalence test for signed forbidden patterns\par}
\medskip Sarvesh Kapre \quad December 12, 2026
\end{center}

\noindent\textbf{Question.} In \href{https://mathoverflow.net/q/514947}{MathOverflow 514947}, bailandiMO asks when two systems of signed graph patterns give the same avoidance class, and whether completing and deleting patterns yields a canonical test. We give a finite equivalence test and a two-vertex obstruction to uniqueness for the generalized deletion rule in that question.

\paragraph{Patterns and completions.} A pattern on a finite vertex set specifies disjoint sets of required edges and required nonedges. The remaining pairs are free. A realization is an injection preserving all the requirements. For a family $P$, call a simple graph $P$-free if it realizes no member. A full specification assigns every free pair either status, giving an ordinary graph. Realizing a pattern amounts to containing an induced copy of one of its full specifications.

\paragraph{Finite test.} Let $P,Q$ be finite and let $N$ be the greatest order in their union, using zero for the empty union. The two avoidance classes agree on all simple graphs if and only if they agree on every graph of order at most $N$. Indeed, suppose some $Q$-free graph realizes a member $p$ of $P$. Restrict to the induced graph on the image of $p$. The same injection still works, and any realization of a member of $Q$ there would work in the original graph. This gives a witness on at most $N$ vertices, even if the original graph was infinite. Interchanging $P,Q$ deals with the opposite difference.

One can thus expand each family into full specifications, identify isomorphic copies and discard any graph containing a smaller one in the list as an induced subgraph. The survivors are exactly the minimal forbidden induced graphs. Indeed every minimal obstruction must equal a full specification on its entire vertex set by the restriction argument. This gives a canonical list up to isomorphism.

\paragraph{Deletion can have two terminal outcomes.} On two vertices write $W$ for the pattern with the pair free, $E$ for a required edge and $F$ for a required nonedge. From $\{W,E,F\}$ delete $W$, since every realization forces either $E$ or $F$. Alternatively delete $E$ and then $F$, since each forces $W$. Both $\{E,F\}$ and $\{W\}$ exclude exactly the graphs with at least two vertices.

Neither family allows further deletion. An isolated pair and a single edge witness the two separate requirements, and any two vertices witness $W$. Nor can a pattern be strictly strengthened under the remaining prohibitions. Each specified pair already fixes its only adjacency, while the wildcard permits both choices. The same two-vertex witnesses rule out adding vertices. Hence the two irreducible outputs cannot be joined. This argument uses deletion by a disjunction of patterns, as in the question's addendum. It leaves the narrower rule of deleting only a single superpattern separate.

\paragraph{Verification.} The Lean file \texttt{ForbiddenPatterns.lean} proves the finite criterion, the minimal-obstruction criterion and both terminal outcomes. The unrestricted host in the formal equivalence statement has vertex type in the first universe.

\par\medskip\noindent{\small\textbf{Proof files and authorship.}
\href{https://github.com/sarveshkapre/discoveries/tree/455bd8e7ad35d92e4be0a9a040e54573e6d30ee2/solves/signed-forbidden-patterns}{Lean source at the proof revision}. Sarvesh Kapre directed the research and reviewed the full mathematical argument. OpenAI Codex developed the arguments, wrote the Lean proofs and drafted the manuscript. The text is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\end{document}